\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=0.9in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The real-cap square cut-rank defect and its pure maximizers: Heddon's Conjecture 7.1},pdfauthor={AI-generated research under the direction of Tualatin Kerman},pdfsubject={Tensor geometry, mathematical optimization, formal verification},pdfkeywords={Heddon conjecture, cut rank, tensor, Lean}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\defect}{D_L}
\title{The real-cap square cut-rank defect and its pure maximizers: Heddon's Conjecture 7.1}
\author{AI-generated research under the direction of Tualatin Kerman}
\date{December 28, 2026}
\begin{document}
\maketitle
\begin{abstract}
We prove Heddon's Conjecture 7.1 for the real six-cut face relaxation of the unit-square cut-rank defect, for every real dimension parameter $d>1$ and integer number of summands $m\ge3$. We also resolve the accompanying optimizer-purity question: every maximizing table belongs entirely to the matching family or entirely to the single-side family, with explicitly classified multiplicities. Even at a transition where the two family values coincide, no mixed table is optimal. The proof uses normalization to common row price, a supporting-plane reduction to seven vertex prices, a uniform two-configuration exponential envelope for middle prices, and strict quantitative estimates for the remaining two prices. The maximum and equality classification are independently machine-checked in Lean 4 with Mathlib; we describe the verification scope and its reproducibility. This is an AI-generated preprint, not a claim of priority or peer review.
\end{abstract}

\section{Setting and main result}
Let the four legs of a nonzero tensor lie at the cyclic vertices $A,B,C,D$ of a unit square. Heddon's six-cut relaxation uses the singleton cuts and the adjacent balanced cuts $AB|CD$, $BC|DA$, in the order $A,B,C,D,AB,BC$ \cite{heddon}. The weighting constants are
\[
t=\sqrt2-1,\quad s=(1-t)/2,\quad w=(s,s,s,s,t,t),\quad C(y)=w\cdot y.
\]
Thus $2s+t=1$, $t/s=\sqrt2$, and $s<t<1/2$. The total weight is two. Heddon's Theorem A already establishes the maximum value for integer $d\ge2$ and $m\ge3$, on the real relaxation and on actual direct sums over every field. Here the claims concern the real-cap extension and the full equality classification raised in his Section 7. We make no claim about the spectral defect $E_m$.

For $L=\log d>0$, define the normalized feasible polytope $F\subset\R^6$ by $0\le y_i\le1$ for $i=0,1,2,3$ and
\[
|y_i-y_{i+1}|\le y_{4+(i\bmod 2)}\le y_i+y_{i+1}
\quad(i=0,1,2,3),
\]
where singleton indices are read cyclically. The original face relaxation is $LF$. For a table $Y\in F^m$, write
\[
\defect(Y)=G_m(LY)-2\log m
=\sum_{i=0}^5w_i\log\left(\frac1m\sum_{j=1}^m e^{LY_{ji}}\right)
-L\max_j C(Y_j).
\]
Write $h=\lfloor m/2\rfloor$ and $k=h-1$ if $m\equiv2\pmod4$, otherwise $k=h$. Define
\[
J(q,a)=\log\left(1+\frac{a(m-a)}{m^2}\frac{(q-1)^2}{q}\right),
\quad B_M=tJ(d^2,h),\qquad B_S=sJ(d,k)+(1-s)J(d,h).
\]

\begin{theorem}\label{thm:main}
For every real $d>1$ and integer $m\ge3$, the maximum of $\defect$ is $B=\max(B_M,B_S)$. Every maximizing table, up to permutation of its rows, is of one of the following two types:
\begin{enumerate}
\item Matching: the two rows $111102$ and $111120$, with multiplicities $h,m-h$ in either order. This family is optimal if and only if $B_M\ge B_S$.
\item Single side: the four rows $110001,011010,001101,100110$ in cyclic order. For $m=4n+q$, $0\le q<4$, each multiplicity is $n$ or $n+1$, and exactly $q$ are $n+1$. If $q=2$, the two larger multiplicities must be adjacent in the cyclic order. This family is optimal if and only if $B_S\ge B_M$.
\end{enumerate}
Each six-digit string gives the normalized coordinates in the stated order. At equality $B_M=B_S$, the optimizer set is exactly the union of the two pure families, with no table mixing their rows.
\end{theorem}
For integer local dimension, the rank inequalities and realizability statements of Heddon's Lemma 2.3 and Theorem A give the corresponding equality classification at the level of log-rank profiles of actual arrays. This does not assert that all arrays sharing a profile are isomorphic.

\section{Optimizing the multiplicities}
Within the matching family the two balanced cuts are complementary, so multiplicities $a,m-a$ give $tJ(d^2,a)$. Within the side family put the four counts in cyclic order $(a,b,f,e)$ and set $U=a+e$, $V=a+b$, $Z=b+e$. The three complementary pairs of columns give
\[
sJ(d,U)+sJ(d,V)+tJ(d,Z).
\]
The inverse is
\[
(a,b,f,e)=\tfrac12(U+V-Z,\ V+Z-U,\ 2m-U-V-Z,\ U+Z-V).
\]
In particular $U+V+Z$ is even. Each $J$ decreases strictly with distance from $m/2$. For $q=0$ all three counts can sit at the midpoint. For $q=1$ zero or two of the three counts round upward; for $q=3$ one or three round upward. For $q=2$ their midpoint sum is odd, so at least one count moves by one unit. The least loss moves exactly one of $U,V$ because $s<t$. The inverse above gives precisely the stated side multiplicities, all nonnegative, including $m=3,6$. Every maximum side table has both 0 and 1 in each singleton column. Hence the two family values are attained. Since $a(m-a)/m^2\ge2/9$ for $a=h,k$, we also have
\begin{equation}\label{eq:lower}
B\ge M(L):=t\log(1+\tfrac89\sinh^2L),\qquad
B\ge S(L):=\log(1+\tfrac29(d-2+d^{-1})).
\end{equation}

\section{Supporting-plane reduction and equality}
Let $H=(1,1,1,1,2,2)$. Move each row towards $H$ until its price equals the original maximum price. Each coordinate increases weakly and any initially cheaper row has at least one strict increase. The maximum penalty stays fixed. All maximizing tables therefore have common price.

\begin{lemma}\label{lem:vertices}
The polytope $F$ has fifteen vertices. In increasing groups of price these are:
\[
\begin{array}{cl}
0&000000\\
1&\text{four single-side rows}\\
4s&111100\\
\sqrt2&101011,010111\\
3s+2t&\text{four rows with three singleton ones and two balanced ones}\\
2&111102,111120\\
2\sqrt2&H.
\end{array}
\]
\end{lemma}
\begin{proof}
Write the first four coordinates as
$(r+x-y+z,r+x+y-z,r-x+y+z,r-x-y-z)$, and write the last two as $u,v$. The four triangle constraints become
\[
2(|y|+|z|)\le u\le2(r-|x|),\qquad
2(|x|+|z|)\le v\le2(r-|y|).
\]
Consequently $R=r-|x|-|y|-|z|\ge0$. Set $p=2|x|$, $q=2|y|$, $b=2|z|$.
According to the signs of $x,y,z$, select respectively $AB$ or $CD$, $BC$ or $DA$, $AC$ or $BD$ (the first when positive). Subtract $p,q,b$ times their two-point rows. The remainder is
$(R,R,R,R,u-q-b,v-p-b)$, whose final coordinates lie in $[0,2R]$. This is $R$ times a convex combination of the four rows with every singleton equal to 1, or zero if $R=0$.
The selected pairs form a star or a triangle. In the star case the sum of coefficients $R+p+q+b$ equals the maximum singleton and is at most 1. In the triangle case set $a=\min(p,q,b)$ and replace $a$ copies of each of the three pairs by $2a$ copies of the triple row. Each balanced cut separates exactly two triangle edges, so this preserves all coordinates. Then $R+p+q+b-a$ equals the largest singleton. Complete the resulting combination by adding the zero row. Conversely each listed row has all singleton coordinates equal to 0 or 1 and each balanced coordinate at an endpoint of its feasible interval. It is therefore extreme.
\end{proof}

For a common-price table $X$, set
\[
p_{ji}=\frac{e^{LX_{ji}}}{\sum_k e^{LX_{ki}}},
\qquad P_X(Y)=L\sum_{ji}w_i p_{ji}Y_{ji}-LC(Y_1).
\]
If $Y$ has equal row prices (not necessarily those of $X$), then
\begin{equation}\label{eq:tangent}
\defect(Y)-\defect(X)\ge P_X(Y)-P_X(X).
\end{equation}
For each column this follows from $\log u\le u-1$ applied to the ratio of its new and old probability weights. Equality requires equality of the softmax distributions columnwise, equivalently $Y-X$ is constant within each column; all the weights are positive.

Suppose $X$ has price $c>0$. For a given row $x$, denote the corresponding linear contribution to $P_X$ by $f(x)$ (the first row also includes the linear price penalty). Choose a vertex $a$ of price below $c$ maximizing
\[
R_a=\frac{f(a)-f(x)}{c-C(a)}.
\]
With $R=R_a$, take a vertex $b$ maximizing $f+RC$, choosing the highest price among ties. Then $C(b)\ge c$: every vertex of price below $c$ has corrected value at most $f(x)+Rc$, and the convex decomposition of $x$ has average corrected value exactly this number. If the maximum equals that value, the decomposition itself uses only maximizing vertices and includes one of price at least $c$. The point on $[a,b]$ at price $c$ has $f$ at least $f(x)$, by linearity and the corrected value of $a$. Do this for every row, then move simultaneously along the chosen chords with a common parameter given by price. The interval of permitted prices is the intersection of all chord price intervals. The functional $P_X$ is affine in this parameter, so one endpoint gives at least the initial value. At that endpoint at least one row is a vertex; all other rows are either vertices of this price or interior points of chords strictly spanning it. Call the latter strict chord rows. Price zero and price $2\sqrt2$ allow only one row, and have defect zero, below $B$.

This reduces the search to the remaining five vertex prices. Furthermore if $X$ is optimal, the resulting $Y$ is optimal too and equality in \eqref{eq:tangent} implies $Y-X$ is a column translation. If $Y$ is a classified matching table, both balanced columns contain 0 and 2. Their translations vanish, and a balanced coordinate equal to 2 forces all singleton coordinates in that row to be 1. Thus the four singleton translations vanish as well. For a classified side table each singleton column contains 0 and 1, so the singleton translations vanish. Every side row has a zero singleton, whose two incident constraints determine both balanced coordinates, so those translations also vanish. Establishing that all candidate maximizers are classified pure tables therefore suffices.

\section{A continuous envelope for middle prices}
We exclude every common price in $[\alpha,\gamma]$, where $\alpha=4s$ and $\gamma=3s+2t$; this covers the three middle vertex prices.

\begin{lemma}\label{lem:two}
For $4s\le c<2$, set $r=(c-4s)/t$, $f(x)=e^{Lx}$, and
\[
K_c=(1,1,c-1,c-1,0,c),\quad X_c=(1,1,1,1,0,r),
\quad F_\beta(y)=s\sum_{i<4}f(y_i)+\beta t\sum_{i\ge4}f(y_i).
\]
If $y\in F$ has price $c$ and $0\le\beta\le1$, then
$F_\beta(y)\le\max(F_\beta(K_c),F_\beta(X_c))$.
For $\beta=1$ the maximum is attained at $K_c$.
\end{lemma}
\begin{proof}
Both reference rows are feasible and have price $c$. Let $b$ and $h'$ be the larger and smaller balanced coordinates of $y$. The two disjoint singleton pairs corresponding to $b$ each sum to at least $b$, so all singleton coordinates lie in $[b-1,1]$ and $c\ge b+th'$. Their total weighted deficit from 1 is $t(b+h'-r)$. Denote the secant slope of $f$ by $S_f(u,v)$ (at coincident points take the derivative) and put $P(b)=S_f(b-1,1)$. The secant bound on singleton columns gives
\begin{equation}\label{eq:envelope}
\frac{F_\beta(y)-F_\beta(X_c)}{t}
\le\beta(f(b)+f(h')-f(r)-1)-(b+h'-r)P(b),
\end{equation}
with equality at the two reference rows.

Let $H_0(z)=\sinh(z)/z$ with $H_0(0)=1$. Its even power series has positive coefficients, so it increases on the nonnegative axis. For $0\le u\le b<2$,
\[
\frac{S_f(u,b)}{P(b)}=e^{Lu/2}
\frac{H_0((b-u)L/2)}{H_0((2-b)L/2)}
\]
increases with $b$. The reference lines intersect at
$\beta_*=P(c)/S_f(r,c)\in(0,1]$, using $c-r=\sqrt2(2-c)$.
If $b\ge r$, convexity bounds the exponential difference in \eqref{eq:envelope} by $(b+h'-r)S_f(r,b)$; the slope ratio gives the desired inequality at $\beta_*$. If $b<r$, put $z=b+h'-r$. Then $0\le z\le h'\le b<r$ and convexity yields $f(b)+f(h')\le f(r)+f(z)$. The exponential difference is at most $zS_f(0,b)$, and
\[
S_f(0,b)/P(b)\le S_f(0,c)/P(c)\le S_f(r,c)/P(c).
\]
Thus the inequality holds at $\beta_*$ in this case as well.

For $\beta=1$ write $\lambda(b)=S_f(0,b)-P(b)$. Then
\[
(F_1(y)-F_1(X_c))/t\le (b+h')\lambda(b)+r(P(b)-S_f(0,r)).
\]
The right side equals the reference difference at $b=c,h'=0$. The function $P$ increases; $\lambda(b)\le0$ for $b\le1$. For $1\le b\le c$, write $\lambda(b)=(b-1)D(b)$, with $D$ nonnegative and increasing. Indeed
\[
\lambda(b)=Le^{Lb/2}\bigl[H_0(Lb/2)-H_0(L(2-b)/2)\bigr].
\]
With $v=b-1$, each power-series term after division by $v$ has nonnegative coefficients in $v$; the value at zero extends continuously. Since
\[
c(c-1)-(b+h')(b-1)\ge h'[t(2b-1)-(b-1)]+t^2(h')^2\ge0
\]
by $b\le2$ and $3t>1$, the right side is at most the value at $c,0$. At $\beta=0$, $X_c$ bounds all rows immediately. Affine interpolation on $[0,\beta_*]$ and $[\beta_*,1]$ finishes the proof.
\end{proof}

Take positive log tangent points $A\le B_0$ for the singleton and balanced column means. By $\log x\le\log A+x/A-1$ and Lemma~\ref{lem:two},
\begin{equation}\label{eq:cut}
\defect(Y)\le\max_{Z=K,X}
\{4s\log A+2t\log B_0-cL-2+F_{A/B_0}(Z_c)/A\}.
\end{equation}
Choose the tangent points at the two prices $\alpha,\gamma$, then interpolate their logarithms affinely in $c$. Each of the two expressions inside the maximum is convex in $c$ (a sum of an affine function and positive multiples of exponentials of affine functions). It thus suffices to establish strict upper bounds at the two endpoint prices.

\subsection{Small caps: \texorpdfstring{$1<d\le4$}{1 < d <= 4}}
At $c=\alpha$, use $A=B_0=d^{c/2}Q$, with
$Q=2s\cosh((1-c/2)L)+t\cosh(cL/2)$. By the $\beta=1$ bound, \eqref{eq:cut} becomes $\defect\le2\log Q$. Let $x=\cosh L-1\le9/8$. The power series gives $\cosh(uL)\le1+u^2x$ for $0\le u\le1$; the coefficient $2s(1-\alpha/2)^2+t(\alpha/2)^2$ is less than $1/4$. Hence $Q\le1+x/4$, and
\[
(1+x/4)^5<1+\tfrac89x(2+x).
\]
Indeed the linear coefficient $5/4$ is less than $16/9$; the remaining coefficients after division by $x^2$ sum to at most
$5/8+5(9/8)/32+5(9/8)^2/256+(9/8)^3/1024<8/9$.
Since $5t>2$, we get $\defect<M(L)$.

At $c=\gamma$, write $a=1-\gamma/2$, $b=\gamma/2$. Take $A=d^b\cosh(aL)$, $B_0=d^b\cosh(bL)$, the reference column means for $K_c$. Here $\beta_*\le e^{-rL/2}$ by the slope ratio and
$\log\cosh(bL)\le b^2L^2/2<rL/2$, using $\tanh x\le x$, $L\le\log4<7/5$, $b^2<73/100$, and $r=(3-t)/2>6/5$. Hence $A/B_0\ge\beta_*$ and the $K_c$ branch applies:
\[
\defect\le4s\log\cosh(aL)+2t\log\cosh(bL).
\]
Put $z=\sinh^2L\le225/64<4$. Convexity yields $\cosh^2(uL)\le1+u^2z$ for $0\le u\le1$. Since $2s/t=\sqrt2<3/2$, $a^2<1/45$, we obtain
\[
e^{\defect/t}\le(1+a^2z)^{\sqrt2}(1+b^2z)
\le(1+\tfrac85a^2z)(1+b^2z)<1+\tfrac89z.
\]
The penultimate inequality is $(1+u)^{3/2}\le1+8u/5$ for $0\le u\le1/10$, by its derivative. The last uses
$73/100+(8/225)(1+4\cdot73/100)<8/9$. This gives $\defect<M(L)$ throughout the interval of prices.

\subsection{Intermediate and large caps}
Set $\ell(L)=t\log(2d^2/9)$. The following exact rational tangent choices certify positive slack between $\ell$ and both branches of \eqref{eq:cut}.
\[
\begin{array}{ccrrr}\toprule
 d & c&A&B_0&\text{strict slack lower bound}\\\midrule
4&\alpha&2.7&2.9&0.08254\\
4&\gamma&3.33&5.83&0.02114\\
155&\alpha&91.04&154.90&0.000942\\
155&\gamma&96&2720&0.26872\\\bottomrule
\end{array}
\]
These inequalities are finite rational certificates, not floating-point comparisons. For clarity, they can be checked by the following uniform bound: for $|u|=|x/16|\le1$,
\[
e^x\le\left(\sum_{j=0}^{11}\frac{u^j}{j!}+
\frac{13|u|^{12}}{12\cdot12!}\right)^{16}.
\]
The remainder follows from the geometric majorant with ratio $1/13$. Bounds on logarithms follow by comparing exponentials to their positive arguments (taking reciprocals for opposite signs). Use $0.4142135623<t<0.4142135624$ and rational outward bounds on the terms. The companion module \texttt{Anchors.lean} checks the endpoint certificates in Lean rather than relying on numerical optimization.

The interpolation already described bounds all middle prices at $d=4,155$. At fixed $Y$, $\defect-\ell(L)$ is convex in $L$: the second derivative of each log-exponential term is a nonnegative variance. Consequently $\defect<\ell(L)<M(L)$ whenever $4\le d\le155$; for the last inequality the difference of log arguments is $(5+2d^{-2})/9$.

For $d\ge155$, every singleton is at most 1 and both balanced coordinates are at most $c$, so the derivative with respect to $L$ is bounded by
\[
\defect'\le4s+(2t-1)c <
\frac{2(d^2-1)}{2d^2+5d+2}=S'(L).
\]
The initial difference $S(\log155)-\ell(\log155)>0.000288$ and the tail slope gap $>0.01348$ follow from the same rational bounds and are checked in \texttt{Anchors.lean}. Integrating gives $\defect<S(L)$. This excludes the entire middle-price interval in all cases.

\section{Strict losses at the two remaining prices}
Let $T=\tanh(L/2)$ and $x=\tanh L$. The exact identity
\[
J(e^{2u},a)=2\log\cosh u+
\log\left(1-\frac{(m-2a)^2}{m^2}\tanh^2u\right)
\]
expresses the loss due to integer rounding. For odd $m$, the two losses are $-\log(1-T^2/m^2)$ and $-t\log(1-x^2/m^2)$. For even $m$ the only possible nonzero loss is $-s\log(1-4T^2/m^2)$ when $m\equiv2\pmod4$. By $-\log(1-v)<v/(1-v)$ for $0<v<1$, $1/(m^2-1)\le3/(8m)$ for $m\ge3$, and $4/(m^2-4)\le3/(4m)$ for $m\ge6$, we have
\begin{equation}\label{eq:round}
2\log\cosh(L/2)-B_S<3T^2/(8m),\quad
2t\log\cosh L-B_M<3tx^2/(8m).
\end{equation}

\subsection{Price one}
Every coordinate lies in $[0,1]$: in particular, a balanced coordinate is bounded above by each of its two disjoint singleton pair sums, so it is at most the price. For $W(y)=\sum_iw_i d^{y_i}$ the exponential chord bound gives $W(y)\le 1+d$. Using the tangent point $A=(1+d)/2$ for every column gives
\[
\defect\le 2\log\cosh(L/2)-\frac1{mA}\sum_j(1+d-W(Y_j)).
\]
If $d\le20$, set $b=\cosh(L/2)$, so $1<b\le21/(4\sqrt5)<23/9$.
The identity
\[
1+\tfrac{32}9b^2(b^2-1)-b^5
=(b-1)[(\tfrac{23}9-b)b^3+\tfrac{23}9b^2-b-1]>0
\]
and $5t>2$ yield $M(L)>2\log b$. Thus this entire price layer is excluded for small caps.

For $d\ge20$, each strict chord row has the form $u/C(u)$ with vertex $u$ of price greater than 1 (the only cheaper vertex is zero). Except for matching vertices, the vertex table implies all its coordinates are at most $6/7$. The exponential chord bound on this interval, and $d>(3/2)^7$, give
\[
W\le2+\tfrac76(d^{6/7}-1)<\tfrac56+\tfrac79d<\tfrac{13}{16}(1+d).
\]
If $u$ is a matching vertex,
$W/(1+d)=t+4s\sqrt d/(1+d)<t+s<3/4$.
In both cases a single strict chord row incurs total loss greater than $3/(8m)$ in the tangent estimate, exceeding the rounding loss in \eqref{eq:round}. Therefore no surviving optimum contains a strict chord row of price one.

\subsection{Price two}
Each strict chord row at price two has the form $y=(1-\eta)u+\eta H$, with $\eta=(2-C(u))/(2\sqrt2-C(u))$. Each balanced coordinate of $u$ is at most 1; if either is zero, $C(u)\le4s$ and $\eta\ge1/2$. Writing $z_i=y_i-1$, the singleton coordinates lie in $[-(1-\eta),0]$ and the balanced ones in $[0,\eta]$ (for zero balanced coordinates the preceding bound ensures the lower endpoint). Put
$P=t(z_4+z_5)=-s\sum_{i<4}z_i$.
The sum of the balanced coordinates does not exceed the sum of the singleton coordinates, by adding the pair constraints. Thus $2=C(y)\ge(s+t)(y_4+y_5)$, so $P\le2t^2$. It follows that
\[
D_y:=\tfrac12\sum_iw_i z_i^2\le
\tfrac12((1-\eta)P+\eta P)\le t^2<5t/8.
\]
Take tangent points $d$ for the singleton columns and $d\cosh L$ for the balanced columns. The normalized row contribution is
\[
\chi(y)=s\sum_{i<4}e^{Lz_i}
+t\sum_{i\ge4}e^{Lz_i}/\cosh L.
\]
Matching vertices have $\chi=2$. For $a\ge0$, since $x\le L$,
$e^{-aL}\le e^{-ax}\le1-ax+a^2x^2/2$.
For $0\le v\le1$, we have
\[
g(x)=e^{vL}/\cosh L=(1+x)^{(1+v)/2}(1-x)^{(1-v)/2}.
\]
Here $g\ge\sqrt{1-x^2}$ and
$g''=-(1-v^2)g/(1-x^2)^2\le-(1-v^2)$.
Integrating twice from zero gives
$g(x)\le1+vx-(1-v^2)x^2/2$.
Adding with weights cancels the linear terms, so
$\chi(y)\le2-(t-D_y)x^2$.
One strict chord row costs at least $(t-t^2)x^2/m>3tx^2/(8m)$, strictly exceeding the matching rounding loss. Thus any surviving optimum at price two contains only matching vertices.

The two extreme prices were already excluded, all intermediate prices were excluded in Section 4, and strict chord rows at prices one and two have been excluded here. The multiplicity calculation and translation rigidity now prove Theorem~\ref{thm:main}, including its equality case. \hfill$\square$

\section{Formal verification and scope}
The companion Lean project proves the main theorem directly from the original six inequalities, weighted objective, and explicit row-family formulas, rather than assuming the candidate list or an optimizer in advance. Its primary declarations are in \texttt{Main.lean}, namespace \texttt{HeddonReview.Raw}:
\begin{center}
\begin{tabular}{ll}\toprule
Declaration&Content\\\midrule
\texttt{conjecture\_7\_1}&Existence and value of the greatest objective\\
\texttt{equality\_iff}&Maximization iff classified pure optimizer\\
\texttt{value\_iff}&Objective equality iff classified pure optimizer\\
\texttt{purity}&Exclusion of mixed optimal tables\\
\texttt{tie}&Both pure families attain in the equality case\\\bottomrule
\end{tabular}
\end{center}
Here \texttt{Raw.lean} encodes the six coordinates and unshifted objective. The independent verification file \texttt{DotCheck.lean} transcribes the original objective and optimizer question separately and proves the corresponding declarations \texttt{DotCheck.conjecture\_7\_1\_original} and \texttt{DotCheck.purity\_original}, linking them to the checked result. The 109-module project was rebuilt with Lean v4.34.1 and Mathlib v4.34.1, including kernel replay using the distribution's Lean checker. The axiom audit of the main declarations uses only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. No added axiom or proof placeholder is needed for the theorem in this article. Additional mathematical statements in the archival research package are not asserted in this preprint.

The public companion repository, at the verified immutable commit, is
\begin{center}
\href{https://github.com/TulaltinKerman/heddon-conjecture-7-1-lean/tree/e72ace6753998545a75e93d5ce1e5eff7931ff7a}{GitHub: heddon-conjecture-7-1-lean, verified commit}\\
\texttt{e72ace6753998545a75e93d5ce1e5eff7931ff7a}.
\end{center}
From the companion project's \texttt{lean} directory, with the stated Lean toolchain and network access for dependencies, run:
\begin{verbatim}
lake update
lake exe cache get
lake build
python3 -I -B audit.py
\end{verbatim}
Inspect the five named declarations, their \texttt{\#print axioms} output, and the separately supplied original-statement check. Mathematical formalization certifies the Lean statements relative to the imported foundations; it does not by itself certify scientific priority or replace external examination of the correspondence to the published conjecture.

\section*{AI provenance and status}
This research was directed by Tualatin Kerman. The mathematical proofs and original Lean formalization were generated by OpenAI Codex using GPT-6.3 Astra. OpenAI Dot separately rebuilt and kernel-replayed the formal project, and performed an independent semantic check against a transcription of the original statement. The manuscript was prepared with AI assistance from the proof materials. No human derivation or independent human understanding of the proof is asserted. The manuscript has not been peer reviewed. The results already established for integer parameters in Heddon's article are credited there; no assertion of publication priority is made here.

\end{document}